\documentclass[a4paper,12pt,reqno]{amsart}
\usepackage{amssymb,booktabs}
\usepackage[a4paper,textwidth=148mm,textheight=234mm,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title[Subgroup growth and arithmetic lattices]{Subgroup growth of virtually free groups\\ and the counting of $p$-adic arithmetic lattices}
\author{Xingyi Chen}
\date{December 22, 2026}
\subjclass[2020]{Primary 20E07; Secondary 20E08, 11F06}
\keywords{Virtually free groups, subgroup growth, Euler characteristic, arithmetic lattices}
\thanks{Earlier versions of the \href{https://github.com/xingyichen069-ctrl/which-n/blob/05be7e4e75e87a2cc53c5df1b1f791b955afd062/problems/t20-euler-equality/E02.md}{subgroup growth criterion} and the \href{https://github.com/xingyichen069-ctrl/which-n/blob/05be7e4e75e87a2cc53c5df1b1f791b955afd062/research/t20/lattice-growth.md}{lattice counting argument} appear in the public \texttt{which-n} repository (commit \texttt{05be7e4}, December 20, 2026).}
\thanks{AI systems developed arguments, checked calculations and drafted the text under the contributor's direction. Lean~4 verifies selected finite-action and index lemmas. The main results have not been fully formalized.}
\hypersetup{pdftitle={Subgroup growth of virtually free groups and the counting of p-adic arithmetic lattices},pdfauthor={Xingyi Chen}}
\begin{document}
\begin{abstract}
We prove that the subgroup growth coefficient of an infinite finitely generated virtually free group $G$ equals $-\chi(G)$ precisely when $G$ contains no $C_\ell\times F_2$ with $\ell$ prime and $F_2$ free of rank two. When equality fails, a normalizer of a prime-order subgroup gives an explicit lower bound for the gap. We deduce an estimate uniform over lattices in $\PSL_2(K)$ for any finite extension $K/\Q_p$. Together with Eisenmann's theorem on maximal arithmetic lattices this removes the root-of-unity condition from his arithmetic lattice count.
\end{abstract}
\maketitle
\markboth{Xingyi Chen}{Subgroup growth and arithmetic lattices}
\section{Introduction}\label{sec:intro}

Can an element of order three in a lattice of $\PSL_2(\Q_3)$ increase its subgroup growth beyond the value predicted by covolume for a torsion-free lattice?

The question arises in counting arithmetic lattices. Let $K/\Q_p$ be finite with residue field of size $q$, and put $H=\PSL_2(K)$. Normalize Haar measure by giving a vertex stabilizer of the Bruhat--Tits tree measure one. If a lattice $\Gamma$ has covolume $y$, each index-$n$ subgroup has covolume $ny$. To count arithmetic lattices of covolume at most $x$, one is thus led to bound the number of subgroups of index at most $x/y$ in a varying overgroup $\Gamma$. The constants must be uniform in $\Gamma$.

Eisenmann \cite[Theorems 1.1, 1.4 and 1.5]{E} obtained two results under different hypotheses. For a single lattice he computed the coefficient assuming that the lattice has no element of order $p$. For the count of arithmetic conjugacy classes he assumed $\zeta_p+\zeta_p^{-1}\notin K$, with $\zeta_p$ a primitive $p$th root of unity. Since $\zeta_3+\zeta_3^{-1}=-1$, the latter hypothesis excludes even $\Q_3$. The Hurwitz quaternion lattice of Example~\ref{ex:hurwitz} shows that the former hypothesis also excludes actual lattices.
We explain why both restrictions can be dropped.

For a finitely generated group $G$ let $a_n(G)$ count subgroups of index exactly $n$, and $f_n(G)$ the free ones, in each case before taking conjugacy classes. Put
\[
 \mu(G)=\limsup_{n\to\infty}\frac{\log a_n(G)}{n\log n},
 \qquad
 \mu_f(G)=\limsup_{n\to\infty}\frac{\log f_n(G)}{n\log n}.
\]
We take natural logarithms and set $\log 0=-\infty$. The limsup allows for divisibility restrictions on indices of free subgroups. For every lattice $\Gamma$ as above we obtain
\begin{equation}\label{eq:local}
 \mu(\Gamma)=\mu_f(\Gamma)=-\chi(\Gamma)=(q-1)y .
\end{equation}
In particular, the coefficient over $\Q_3$ is $2y$ even in the presence of torsion of order three.

\subsection{The general criterion}
Why is the coefficient insensitive to torsion here? In characteristic zero a nonidentity projectivity of finite order has exactly two geometric fixed points. Its centralizer preserves this pair, hence cannot contain a free group of rank two. The next theorem explains why this rules out precisely the obstruction to equality.

A group is virtually free if it has a free subgroup of finite index. If a free subgroup $F_r\le G$ of rank $r$ has index $m$, then $\chi(G)=(1-r)/m$, independently of the choice of subgroup. For infinite finitely generated virtually free groups it is known that $\mu_f(G)=-\chi(G)$, see \cite[p.~2]{S} and the work of M\"uller cited there. Schlage-Puchta \cite[Theorem 3 and Proposition 2]{S} gave a linear program for $\mu$ and asked, just before Proposition~2, when $\mu=-\chi$. He treated the double of a finite group along a subgroup of prime order.

\begin{theorem}\label{th:criterion}
Let $G$ be infinite, finitely generated and virtually free. The following are equivalent.
\begin{enumerate}
\item[(i)] $\mu(G)=\mu_f(G)=-\chi(G)$.
\item[(ii)] Every nonidentity torsion element has virtually cyclic centralizer.
\item[(iii)] For every prime-order subgroup $P\le G$, one has $\chi(N_G(P))\ge0$.
\item[(iv)] No subgroup of $G$ is isomorphic to $C_\ell\times F_2$ for any prime $\ell$.
\end{enumerate}
\end{theorem}
Here $C_\ell$ is cyclic of order $\ell$ and $F_2$ is free of rank two. Finite groups count as virtually cyclic. The main difficulty is to deduce a strict inequality from one negative normalizer characteristic. Different torsion classes may contribute with opposite signs. In Section~\ref{sec:criterion} we construct a finite action in which, among nontrivial finite subgroups, precisely one prescribed prime-order conjugacy class has fixed points. This gives a quantitative gap.

\subsection{Arithmetic consequences}
Let $AL_H(x)$ count $H$-conjugacy classes of arithmetic lattices in $H$ of covolume at most $x$. We use the commensurability convention of \cite[\S7]{E}, recalled in Section~\ref{sec:total}.
\begin{corollary}\label{th:arithmetic}
For every finite extension $K/\Q_p$, with notation and measure as above, every lattice $\Gamma\le H$ satisfies \eqref{eq:local}. There is a constant $C_K\ge1$ depending only on $K$ such that for all such lattices and all integers $n\ge1$,
\begin{equation}\label{eq:uniform}
 \sum_{j\le n}a_j(\Gamma)\le(C_Kn)^{(q-1)yn}.
\end{equation}
Using also Eisenmann's maximal arithmetic lattice bound \cite[Theorem 1.3]{E}, we have
\begin{equation}\label{eq:global}
 \log AL_H(x)=(q-1)x\log x+O_K(x)\qquad(x\to\infty).
\end{equation}
\end{corollary}
Equation \eqref{eq:local} concerns a fixed lattice. Substituting $n=\lfloor x/y\rfloor$ in \eqref{eq:uniform} bounds the factor $yn$ in the logarithm by $x$. This is where uniformity enters the passage to \eqref{eq:global}. Sections~\ref{sec:local} and~\ref{sec:total} treat the two steps separately and may be read first for the arithmetic application.
\section{Finite actions and subgroup growth}\label{sec:action}
Let $G$ be infinite, finitely generated and virtually free. By the theorem of Karrass, Pietrowski and Solitar and Bass--Serre theory \cite{K,T}, $G$ acts without inversions on a tree $T$ with finite vertex stabilizers and finite connected quotient $X=G\backslash T$. Write $A_v,E_e$ for stabilizers of chosen lifts of the vertices and unoriented edges. Each edge group embeds in the vertex group at either end. Choose a spanning tree in $X$. Identify the images along its edges and introduce a generator, called a stable letter, for each remaining edge to conjugate the images element by element. Loops and parallel edges are allowed.

For a nonempty finite $G$-set $\Omega$, write $o_B$ for the number of orbits on restriction to $B$. Put
\begin{equation}\label{eq:objective}
 L(\Omega)=\sum_e o_{E_e}-\sum_v o_{A_v},\qquad
 \chi(G)=\sum_v\frac1{|A_v|}-\sum_e\frac1{|E_e|}.
\end{equation}
Each unoriented edge is counted once. The second formula agrees with the definition in the introduction. Indeed, for an index-$m$ subgroup $U$, the total contribution over a term $1/|B|$ in $U\backslash T$ is $m/|B|$, by summing the lengths of the $B$-orbits in $G/U$. For a free subgroup the vertex and edge stabilizers are trivial and one recovers the Euler characteristic of a graph.

\begin{proposition}\label{prop:opt}
Write $b_1(U)=\dim_{\Q}H_1(U;\Q)$. Then $\mu_f(G)=-\chi(G)$ and
\begin{equation}\label{eq:opt}
 \mu(G)=\max_\Omega\frac{L(\Omega)}{|\Omega|}
       =\max_{[G:U]<\infty}\frac{b_1(U)-1}{[G:U]} .
\end{equation}
\end{proposition}
\begin{proof}
We start with the linear program of \cite[Theorem 3]{S}, keeping track of an optimal transitive action. Prescribe an isomorphism type of action on $n$ points at each vertex. If the two restrictions on each edge are isomorphic, labels can be aligned along the spanning tree. Write $c_B$ for the equivariant automorphism order of the local action and $m_W$ for the multiplicity of the orbit $B/W$. The number of labelled actions for fixed compatible types is
\begin{equation}\label{eq:labels}
 n!\frac{\prod_e c_{E_e}}{\prod_v c_{A_v}},
 \qquad c_B=\prod_{[W]_B}m_W!\,[N_B(W):W]^{m_W}.
\end{equation}
There are $n!/c_{A_v}$ root labellings, $c_{E_e}/c_{A_v}$ alignments at a child across its parent edge and $c_{E_e}$ equivariant bijections at each remaining edge. The product runs over $B$-conjugacy classes. Isomorphic orbits can be permuted, and a single orbit map is determined by the basepoint image, giving the factor $[N_B(W):W]$ as in \cite[proof of Lemma 3]{B}. For example, $S_3/C_2$ has three points but only one equivariant automorphism.

Since the local types are finite in number, Stirling's formula gives $\log c_B=o_B\log n+O_B(n)$ uniformly. Indeed $\sum_Wm_W=o_B$ and each $m_W\log(n/m_W)=O(n)$. There are polynomially many multiplicity tables. Each index-$n$ subgroup gives exactly $(n-1)!$ transitive labelled actions. Label the identity coset by $1$ and the rest arbitrarily. An automorphism fixing a point in a transitive action is trivial. Counting all actions gives
\[
 \log a_n(G)\le n\log n\sup_\Omega\frac{L(\Omega)}{|\Omega|}+O_G(n).
\]
Divide multiplicities by $n$, require unit mass at every vertex and match every edge orbit type at the two ends. Restriction is integral linear, so the feasible region is a compact rational polytope. The linear objective $L/n$ attains its maximum at a rational point. Clearing denominators and gluing produces an action. Since $L$ is additive on disjoint unions, every transitive component $G/U$ is still optimal.

Double coset inversion gives $B\backslash G/U\simeq U\backslash G/B$. Thus the local orbits correspond to vertices and edges of $U\backslash T$. Quotienting $U$ by the normal closure of its finite vertex groups gives a free quotient of rank $L+1$, the cycle rank of the underlying graph. This leaves rational first homology unchanged, so $L+1=b_1(U)$.

A finite-index free subgroup shows that the optimum is at least $-\chi(G)\ge0$. For an optimal $U$, put $m=[G:U]$ and $r=b_1(U)\ge1$. Pulling back from the free quotient gives
\[
 a_{mk}(G)\ge a_k(F_r)\ge(k!)^{r-1}.
\]
The last inequality follows by taking a $k$-cycle for the first generator and arbitrary permutations for the others. This proves \eqref{eq:opt} along multiples of $m$. Free subgroups correspond to transitive actions free at each vertex, since this is equivalent to the subgroup acting freely on the tree. Then $L/n=-\chi(G)$. The same lower bound inside any finite-index free subgroup gives $\mu_f(G)=-\chi(G)$.
\end{proof}

\begin{example}\label{ex:loop}
Take $A=C_3^2=\langle u,v\rangle$, $P=\langle u\rangle$ and $Q=\langle v\rangle$. Adjoin a stable letter $t$ to $A$ with relation $tut^{-1}=v$ to obtain $G$. The quotient graph consists of one vertex and one loop, with images of the edge group $C_3$ the distinct lines $P,Q$. Let $A$ act by left multiplication on $\Omega=A/P\sqcup A/Q$. With suitable labels take
\[
 u=(4\,5\,6),\qquad v=(1\,2\,3),\qquad t=(1\,4)(2\,5)(3\,6).
\]
Each restriction has three fixed points and one orbit of size three. The swap $t$ realizes the required conjugacy and makes the action transitive. The edge has four orbits and the vertex two. Thus
\[
 \mu(G)\ge\frac{4-2}{6}=\frac13
 \quad>\quad \frac29=\frac13-\frac19=-\chi(G).
\]
Section~\ref{sec:examples} proves $\mu(G)=1/3$.
\end{example}
\section{Normalizers and fixed points}\label{sec:criterion}
For a finite subgroup $D\le G$ and a local group $B$, let $k_B(D)$ be the number of actual subgroups of $B$ conjugate to $D$ in $G$. Write $N_G(D)=\{g\in G:gDg^{-1}=D\}$ and let $C_G(D)$ consist of elements commuting with every element of $D$.

\begin{lemma}\label{lem:fixed}
If $D$ is a nontrivial finite cyclic subgroup, then $N_G(D)$ is finitely generated and virtually free, with
\begin{equation}\label{eq:normal}
 \chi(N_G(D))=\sum_v\frac{k_{A_v}(D)}{|A_v|}
                -\sum_e\frac{k_{E_e}(D)}{|E_e|}.
\end{equation}
For every nonempty finite $G$-set $\Omega$ one has
\begin{equation}\label{eq:fixed}
 \frac{L(\Omega)}{|\Omega|}=-\chi(G)-
 \sum_{[D]_G}\varphi(|D|)\chi(N_G(D))\frac{|\Omega^D|}{|\Omega|},
\end{equation}
where $[D]_G$ ranges over the conjugacy classes of nontrivial finite cyclic subgroups, $\varphi$ is Euler's totient and $\Omega^D$ is the common fixed set of $D$.
\end{lemma}

\begin{proof}
A finite subgroup fixes a vertex and its fixed set is connected. Every finite subgroup is therefore conjugate into a vertex group, so the sum is finite. Put $N=N_G(D)$. Vertices or edges of a given type $B$ in the fixed subtree $T^D$ are the $xB$ with $U=x^{-1}Dx\le B$. The left $N$-orbits correspond exactly to the $B$-classes of $U$, with stabilizer conjugate to $N_B(U)$. Thus $N\backslash T^D$ is finite. Each class contributes
\[
 \frac1{|N_B(U)|}=\frac{[B:N_B(U)]}{|B|}.
\]
Apply \eqref{eq:objective} to the action of $N$ on $T^D$ to obtain \eqref{eq:normal}. Compare the element-centralizer argument in \cite[proof of Lemma 3.4(ii)]{C}. By Burnside's lemma,
\[
 o_B=\frac{1}{|B|}\sum_{g\in B}|\Omega^{\langle g\rangle}|.
\]
On substitution into $L$ the identity contributes $-\chi(G)|\Omega|$. Group the remaining elements by the cyclic subgroup they generate, allowing $\varphi(|D|)$ generators for $D$. Combining global conjugacy classes and using \eqref{eq:normal} gives \eqref{eq:fixed}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
The kernel of the action of the normalizer on $D$ is $C_G(D)$, a subgroup of finite index. By the rank of a free subgroup of finite index, $\chi(N_G(D))<0$ precisely when $C_G(D)$ contains $F_2$. For $P\le D$ of prime order, $C_G(D)\le C_G(P)$. Conversely a copy of $F_2$ in $C_G(P)$ meets $P$ trivially, giving a direct product. This proves the equivalence of (ii)--(iv). Under these conditions each correction in \eqref{eq:fixed} is nonpositive, so Proposition~\ref{prop:opt} gives (i).

For the converse suppose $|P|=\ell$ is prime and $\chi(N_G(P))<0$. Put $k=\max_v k_{A_v}(P)\ge1$ and $d=\lcm_v|A_v|$. We will show that
\begin{equation}\label{eq:gap}
 \mu(G)\ge-\chi(G)-\frac{(\ell-1)\chi(N_G(P))}{k}>-\chi(G).
\end{equation}
Construct an action on $kd$ points at each vertex $A=A_v$. Among subgroups of $A$ conjugate in $G$ to $P$, take one representative $U$ per $A$-class. Use $d/[N_A(U):U]$ copies of $A/U$, occupying $d[A:N_A(U)]$ points. Add $(k-k_A(P))d/|A|$ regular orbits. These multiplicities are integral and the total size is $kd$.

Each such $U$ fixes $[N_A(U):U]$ points on one copy of $A/U$, hence $d$ points in total. No other nontrivial subgroup has fixed points. On restriction to an edge group $E$ the stabilizers are trivial or have order $\ell$. Thus the multiplicity of $E/V$ for each order-$\ell$ subgroup $V\le E$ is exactly $|\Omega^V|/[N_E(V):V]$. The numerator is $d$ or $0$ according as the image of $V$ is or is not conjugate in $G$ to $P$, so it agrees at both ends. The total size determines the remaining regular orbits. This also works for a loop with different embeddings.

After gluing, only $[P]_G$ contributes to the sum in \eqref{eq:fixed}, with fixed fraction $1/k$. Proposition~\ref{prop:opt} gives \eqref{eq:gap}. Some transitive component attains at least this bound with index at most $kd$.
\end{proof}

\section{Computing the test and comparing a local condition}\label{sec:examples}
\subsection{Finite computation}
List local classes of prime-order subgroups at each vertex. Join the classes containing the two images of each prime-order edge subgroup. The components are exactly the global classes. Edge relations give one direction. For the other, follow the path between fixed vertices in $T^P$. Count each representative $U$ with multiplicity $[B:N_B(U)]$ in \eqref{eq:normal}. Every finite subgroup is conjugate into a vertex group.

\subsection{An upper bound for the six-point example}
In Example~\ref{ex:loop} the lines $P,Q$ fuse, while the other two stay separate. The first class has normalizer characteristic $2/9-1/3=-1/9$ by \eqref{eq:normal}, and $k=2$, giving a gain of $1/9$ in \eqref{eq:gap}. To prove optimality use compatibility $o_P=o_Q$ to write $L=(o_P+o_Q)/2-o_A$. Evaluate this average on individual $A/U$ orbits, which need not themselves be compatible.
\begin{center}\renewcommand{\arraystretch}{1.17}
\begin{tabular}{lccc}
\toprule
$U$ & $|A/U|$ & $(o_P,o_Q)$ & $((o_P+o_Q)/2-1)/|A/U|$\\\midrule
$1$ & 9 & $(3,3)$ & $2/9$\\
$P,\ Q$ & 3 & $(3,1),\ (1,3)$ & $1/3$\\
$R\ne P,Q,\ |R|=3$ & 3 & $(1,1)$ & $0$\\
$A$ &1&$(1,1)$&$0$\\\bottomrule
\end{tabular}\end{center}
Thus $\mu=1/3$ by weighted averaging and the six-point action. Element fixed counts do not in general determine orbit types. The restriction on stabilizer orders is essential to Section~\ref{sec:criterion}.

\subsection{Branching is allowed}
At a lifted vertex $v$ put $A=G_v$, $U\le A$, $m=[A:U]$. The left side of Eisenmann's test \cite[Proposition 4.1, (4.3)]{E} equals
\[
 \begin{aligned}
 &1-\frac m{|A|}+\frac12\sum_{e\in\mathrm{St}(v)}\left(\frac m{|E_e|}-\#(E_e\backslash A/U)\right)\\
 &\qquad=\frac1{|U|}\sum_{1\ne u\in U}\left(1-\frac{\deg_{T^u}(v)}2\right).
 \end{aligned}
\]
Here $\mathrm{St}(v)$ lists outgoing ends in the quotient, twice for loops. Invert double cosets to count $U$-orbits on $A/E_e$. Their disjoint union is the star at $v$. Burnside cancels the identity term. Thus the local test says all nonidentity torsion fixed trees have degree at most two everywhere. Indeed, if an element fixes three adjacent edges, take a prime-order power generating $U$. All nonidentity members still fix those edges.

For $S_3*_{C_2}C_6$ identify a transposition with the unique involution. At $C_6$, taking $U=C_2$ gives $1-3/6+(3/2-3)/2=-1/4$. Yet \eqref{eq:normal} for the edge class gives $1/2+1/6-1/2=1/6$, and other prime classes have no edge term. Thus $\mu=-\chi=1/6$. For a double $A*_P A$ with identical embeddings and $|A|>\ell=|P|$, the test becomes $2/|N_A(P)|-1/\ell\ge0$, recovering \cite[Proposition 2]{S}.
\section{Lattices over local fields}\label{sec:local}
\subsection{The projective line and centralizers}
If an infinite finitely generated virtually free group $G$ embeds in $\PGL_2(k)$ for any field $k$, then $\mu(G)=\mu_f(G)=-\chi(G)$. A nonidentity projectivity has one or two fixed points over $\overline k$. Its centralizer preserves this set. A point stabilizer is a solvable affine group. The pointwise stabilizer of two points is diagonal and has index at most two in the set stabilizer. Neither can contain $F_2$, since every subgroup of finite index in $F_2$ is still nonabelian free. This uses only the sufficiency direction of Theorem~\ref{th:criterion}.

\subsection{Covolume from the action on the tree}
Return to $K$ and $H$ from the introduction. A lattice is a discrete subgroup of finite covolume. The vertices of the Bruhat--Tits tree are homothety classes of full $\calO_K$-lattices in $K^2$. Adjacent classes have nested representatives whose quotient is a line over the residue field. Each vertex has $q+1$ neighbors. Determinant valuation modulo two defines two colors. The group $H$ preserves them and acts transitively on each, by rescaling and adjusting the unit part of the determinant by a basis change. Vertex stabilizers act transitively on incident edges. Both endpoint indices of an edge stabilizer are $q+1$, so the two vertex measures agree, cf. \cite[Chapter II]{T}.

Each compact open vertex stabilizer has a torsion-free open subgroup. Take sufficiently deep congruence in the faithful adjoint representation, where matrix logarithm and exponential are inverse, also for $p=2$. The order of any finite subgroup is bounded by the index of this open subgroup. Taking the larger of the two bounds gives $M_K$, bounding the orders of all vertex and edge stabilizers in every lattice $\Gamma$.

Put $y=\covol_H(\Gamma)$. Decompose $\Gamma\backslash H$ into double cosets for each color separately, with one contribution $1/|A_v|$ per vertex orbit. Counting edges from one color gives
\begin{equation}\label{eq:vol}
 \sum_v\frac1{|A_v|}=2y,\qquad
 \sum_e\frac1{|E_e|}=(q+1)y.
\end{equation}
Thus $y\ge1/M_K$ and $|V(X)|+|E(X)|\le M_K(q+3)y$. The quotient graph is finite, the lattice cocompact, and $\Gamma$ infinite, finitely generated and virtually free. Substitution in \eqref{eq:objective} and the projective line argument prove \eqref{eq:local}.

\subsection{Uniformity}
In \eqref{eq:labels} the number of transitive types at each local group is bounded in terms of $K$ alone. For a fixed compatible table the log count minus $\log((n-1)!)$ is
\[
 \log n +L\log n + O_K\bigl(n(|V(X)|+|E(X)|)\bigr).
\]
There are at most $(n+1)^{O_K(|V(X)|)}$ tables, and \eqref{eq:opt} gives $L\le(q-1)yn$. Hence $\log a_n(\Gamma)\le(q-1)yn\log n+O_K(yn)$. Summing up to $n$ and absorbing the additional $\log n$ into the error proves \eqref{eq:uniform}.

\begin{example}[A 3-adic lattice with torsion of order three]\label{ex:hurwitz}
Let $i^2=j^2=-1$, $ij=-ji$, and let $\calO$ be the Hurwitz order in Hamilton's rational quaternion algebra. It splits at $3$, and the projective image $\Delta$ of $\calO[1/3]^\times$ is a vertex-transitive lattice in $\PGL_2(\Q_3)$ by \cite[Theorem 2.1]{H}. Reduced norms have the form $3^m$, $m\in\Z$, so the determinant is a square exactly when $m$ is even. Thus $\Gamma=\Delta\cap\PSL_2(\Q_3)$ is the color-preserving subgroup and is transitive on each color. The standard vertex stabilizer is $\calO^\times/\{\pm1\}$ of order $24/2=12$. Summing over just this color gives
\[
 y=\frac1{12},\qquad \mu(\Gamma)=(3-1)y=\frac16 .
\]
The norm-one unit $h=(1+i+j+ij)/2$ satisfies $h^2-h+1=0$, hence $h^3=-1$. It is nonscalar, so its projective order is three. Thus the hypothesis of \cite[Theorem 1.5]{E} genuinely fails here.
\end{example}

\section{Counting arithmetic conjugacy classes}\label{sec:total}
Set $J=\PGL_2(K)$. Following \cite[\S7, p.~947]{E}, choose a totally real number field $k$, a finite place $v$, an isomorphism $k_v\simeq K$ and a quaternion algebra ramified at all real places and split at $v$. Let $\calO$ be an order over the ring of $\{v\}$-integers. An arithmetic lattice is one commensurable in $J$ with the projective image of such an $\calO^\times$, allowing all these data and local identifications to vary. Commensurability means the intersection has finite index in both groups. Use the same definition for lattices in $H$.

\begin{proof}[Proof of \eqref{eq:global} in Corollary~\ref{th:arithmetic}]
For the upper bound, determinant modulo squares makes $H$ a normal subgroup of $J$ with
\[
 d=[J:H]=|K^\times/K^{\times2}|<\infty.
\]
Extend Haar measure from $H$ to $J$. For any lattice $M$ in $J$, put $\Lambda=M\cap H$. Computing the covolume of $\Lambda$ in the two ambient groups gives
\begin{equation}\label{eq:index}
 [M:\Lambda]\,\covol_J(M)=d\,\covol_H(\Lambda),
 \qquad [M:\Lambda]\le d .
\end{equation}
It follows that $\covol_J(M)\ge1/M_K$. Each lattice $\Gamma\le H$ being counted has covolume at most $dx$ in $J$. Every discrete overgroup contains it with finite index and is therefore arithmetic. The lower bound on covolumes bounds these indices, so there is a maximal arithmetic overgroup $M$.

Eisenmann's Theorem~1.3 \cite[p.~926]{E} applies to every such $J$. With $\epsilon=1$ the log number of $J$-classes of maximal arithmetic lattices of covolume at most $dx$ is $O_K((\log x)^2)$. Each $J$-class splits into at most $d$ classes under $H$. For a representative $M$ containing a lattice of interest, $z=\covol_H(M\cap H)$ satisfies $1/M_K\le z\le x$. Each such $\Gamma$ has index at most $x/z$ in $M\cap H$. By \eqref{eq:uniform} the log count is bounded by
\[
 (q-1)x\log(C_Kx/z)\le(q-1)x\log x+O_K(x).
\]
Summing over the maximal overgroups adds only $O_K((\log x)^2)$ to the logarithm.

For the lower bound fix a torsion-free arithmetic lattice $\Gamma_0\le H$. For existence, start with a monic irreducible defining polynomial for $K$ over $\Q_p$. By weak approximation choose a monic rational polynomial of the same degree sufficiently close at $p$ and with distinct real roots at infinity. By continuity of simple roots and Krasner's lemma it remains irreducible over $\Q_p$ and defines $K$. Over the resulting totally real field use the classification of quaternion algebras by ramification, adding a finite place away from $v$ if needed for parity. Intersect the corresponding arithmetic lattice \cite[p.~947]{E} with $H$ and take a free subgroup of finite index. Write $y_0=\covol_H(\Gamma_0)$. The rank is $r=1+(q-1)y_0\ge2$.

We claim that each $H$-class contains at most polynomially many index-$n$ subgroups of $\Gamma_0$. Fix one such subgroup $D$. Choose a ball in the free word metric of radius $R=O(\log(n+1))$ with more than $n(4R+1)$ elements. Take more than $4R+1$ elements in the same right coset $Dg$ and multiply on the right by the inverse of one of them. This gives as many elements in $D$ of length at most $2R$. A cyclic subgroup contains at most $4R+1$ such elements by cyclic reduction. Nonidentity centralizers in a free group are cyclic, so two of our elements $u,v$ do not commute.

If $gDg^{-1}\le\Gamma_0$, cocompactness allows us to multiply $g$ on the left by an element of $\Gamma_0$ to place it in a fixed compact set. For a base vertex $o$ and $w\in D$ we have
\[
 \big|d_T(o,gwg^{-1}o)-d_T(o,wo)\big|
 \le 2d_T(o,g^{-1}o)=O(1).
\]
Freeness and cocompactness make word length quasi-isometric to displacement. Thus $gug^{-1},gvg^{-1}$ have length $O(\log(n+1))$ and there are polynomially many image pairs. Each pair determines $g$. Indeed a projectivity centralizing both elements fixes their attracting and repelling endpoints individually in $\partial T=\mathbb P^1(K)$. Equal endpoint pairs would make $u,v$ simultaneously diagonalizable, contrary to noncommutation. The joint centralizer thus fixes at least three points and is trivial. Undoing the left multiplication costs at most $n$ subgroups under $\Gamma_0$-conjugacy, since each subgroup lies in its normalizer.

Take $n=\lfloor x/y_0\rfloor$. There are at least $(n!)^{r-1}$ index-$n$ subgroups in $\Gamma_0$, all arithmetic lattices of covolume at most $x$. Allowing for the polynomial multiplicity gives
\[
 \log AL_H(x)\ge(r-1)\log(n!)-O_K(\log(n+1))
              =(q-1)x\log x+O_K(x).
 \qedhere
\]
\end{proof}

\end{document}